\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,hyperref}

\definecolor{linkblue}{HTML}{174273}
\hypersetup{colorlinks=true,allcolors=linkblue,
  pdftitle={Shorter subexponential zero words for finite rational matrix monoids},pdfauthor={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\srank}{srank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\tr}{tr}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Ftwo}{\mathbb F_2}

\newcommand{\Frob}{\mathrm F}

\title{Shorter subexponential zero words\\for finite rational matrix monoids}
\author{}
\date{Source: \href{https://github.com/egilburg/aimath}{\nolinkurl{github.com/egilburg/aimath}}\\[0.6em]\small Revision r1 \(\cdot\) 20 December 2026 \(\cdot\) \href{https://github.com/egilburg/aimath/tree/shorter_subexponential_mortality-r1/shorter_subexponential_mortality}{Archived edition}}

\begin{document}
\maketitle

\newcommand{\ReportLeanVerified}{}
\section{Document status and AI disclosure}
This report is an AI-generated mathematical artifact maintained for readable
exposition, inspection, and reproducibility. It is not an academic manuscript.
The original mathematical contributions presented here were produced by AI;
established results are credited to their cited sources.
\ifdefined\ReportAIAttribution
\ReportAIAttribution
\else
The submitter reports using Astra and Gemini Neon for mathematical development
and cross-checking.
\fi

The report does not claim mathematical authorship, academic credit,
subject-matter expertise, peer review, or independent expert validation.
It should be assessed from its arguments, cited literature, and accompanying
verification evidence rather than treated as guaranteed correct, complete,
original, significant, or novel.
\ifdefined\ReportLeanVerified
Lean verification establishes only the encoded propositions from their encoded
assumptions in the recorded environment; it does not by itself verify the prose,
interpretation, literature coverage, novelty, or significance.
\else
The mathematical claims have not been formalized in Lean or otherwise
machine-verified beyond LLM review.
\fi

\begin{abstract}
We prove that if a finite monoid of \(d\times d\) rational
matrices contains zero, the supplied generators multiply to zero
in a word of length \(\exp(O(\sqrt d\,\log^2(2d)))\).
The bound counts every occurrence of a generator. It improves the
power of \(d\) in the exponent of the earlier Lean-verified
bound, and the estimate also holds for finite nonnegative real
and tame rational actions. For finite complex actions with
rational traces on every word product and division degrees bounded by
\(m_*\), the logarithm of the shortest zero length is
\(O(\sqrt{dm_*}\,\log^2(2d))\). For arbitrary finite mortal complex actions,
the appendix gives \(O(d^{2/3}\log^{4/3}(2d))\) on the same logarithmic scale.
On rational inputs the first estimate also applies to any fixed positive
ordinary minimum rank.
The proof uses the first nonzero cut in a lattice
filtration to find a short step that lowers rank. It uses Gaussian
estimates for ordinary lattices. The reverse Minkowski theorem
alone gives \(\exp(O(\sqrt d\,\log^3(2d)))\) over the rationals.
Xinping Su's cubic lower bound leaves the general polynomial
upper-bound question open. We give a two-generator version of
Su's example whose products span the full rational matrix algebra.
\end{abstract}

\section{Expanded zero-word length}

Let \(\Sigma\) be a finite alphabet with matrices \(A_a\) of size
\(d\), where \(d\ge1\). Write \(M_w\) for the product of a word
\(w\), in matrix multiplication order, and \(M_\epsilon=I\).
We call the action finite if \(\{M_w:w\in\Sigma^*\}\) is finite.
It is mortal if this set contains zero. For a mortal action write
\(\ell_0=\min\{|w|:M_w=0\}\) and \(L=\log(2d)\).
All word lengths below refer to the original alphabet.

\begin{theorem}\label{thm:main}
For every finite mortal rational matrix action,
\[
  \log(1+\ell_0)=O(\sqrt d\,L^2).
\]
The implied constant is absolute. Using the Gaussian estimate
of Regev and Stephens-Davidowitz alone as the lattice input
gives \(\log(1+\ell_0)=O(\sqrt d\,L^3)\).
\end{theorem}

\begin{corollary}\label{cor:nonnegative}
The same bounds hold for finite mortal actions by entrywise
nonnegative real matrices.
\end{corollary}

\begin{theorem}\label{thm:ordinary}
Let \(s\) be the ordinary minimum rank in a finite rational
matrix monoid, and \(\ell_s\) its shortest attaining length.
If \(b=d-s>0\), then
\[
  \log(1+\ell_s)=
  O\!\left(\min\{b+L,\sqrt{(s+1)b}\,L^2\}\right).
\]
The Annals estimate alone gives the same bound with \(L^3\)
in the second term. If \(s=d\), the empty word attains it.
\end{theorem}

\begin{corollary}\label{cor:tame}
The rational bounds hold for tame rational actions, in which
every word product has only zero or roots of unity as eigenvalues.
The word monoid may be infinite.
\end{corollary}

\begin{theorem}\label{thm:traces}
Suppose a finite mortal complex matrix action has rational
traces on all words. If the division degrees of the rational
simple components are bounded by \(m_*\ge 1\), then
\[
  \log(1+\ell_0)=O(\sqrt{dm_*}\,L^2)
\]
with an absolute implied constant.
\end{theorem}

Kiefer and Ryzhikov give a \(3^{d^2}\) upper bound on finite
rational actions \cite[Theorem 29]{kr}. The earlier all-real
project report gives \(d2^d-\binom{d+1}{2}\) at zero as part of
its result for the ordinary minimum rank \cite{r4}. A subsequent
project proof gives \(O(d^{2/3}L^{2/3}(\log(2+L))^{1/3})\) for
the logarithm on the full finite rational class \cite{i08}.
Theorem~\ref{thm:main} reduces the dimension power to \(1/2\)
on the full finite rational class. Theorem~\ref{thm:traces} gives
the corresponding half-power bound at fixed division degree.
The proofs below apply to signed and reducible rational actions.
Kiefer and Mascle already give a polynomial bound for
nonnegative \emph{integer} generators with joint spectral radius
at most one \cite{km}. That result has a different promise from
Corollary~\ref{cor:nonnegative}.

Rystsov proposed a \(d^2\) bound for finite linear automata
\cite[Conjecture 2]{rystsov}. There are finite-field
counterexamples \cite{rystsovzero}. Kiefer and Ryzhikov asked
about quadratic order over the rationals
\cite[Section 2 of the author's version]{kr}. Su gives a finite
rational two-letter family of dimension \(6m\) with exact
shortest zero length \(m^2(m+1)+1\) for \(m\ge2\) \cite{su}.
It disproves both rational quadratic targets, leaving cubic lower
and subexponential upper growth. The classical \v{C}ern\'y family
with \(d+1\) states gives a different exact example of length \(d^2\).
Its transition matrices restrict to the sum-zero space, where
vanishing is equivalent to resetting all states. Thus general DFA
reset lengths also embed in this problem. Su's signed matrix
construction leaves the general DFA conjecture open.

The proof descends in rank using short words returning to the
image of a current product. If all tested returns retain high
stable rank, a difference involving a low-corank idempotent has
small Frobenius norm. We move a vector from the first available
lattice cut into the image of that difference. The possible
outputs on the vector admit a short binary zero test. If high
stable rank fails, a power of a tested return already removes
enough rank. The proof prices both outcomes in original letters.

\section{Short returns and small differences}

For operators on an \(n\)-dimensional space, the words of length
at most \(n-1\) span the full orbit of any nonzero vector. The
successive spans start with dimension one, and equality at one
step implies invariance. We use this observation over both
\(\R\) and \(\Ftwo\).

Let \(H\) be a current supplied word with matrix of rank \(k>0\).
Use \(H\) for its matrix as well. Factor \(H=P Q\) with \(P\)
injective from the \(k\)-space and \(Q\) surjective onto it.
The returns \(T(w)=Q M_w P\), together with \(I_k\), form a finite
monoid. A product of \(b\) such returns with middle words of length
at most \(D\) lifts to a word of the same rank and length at most
\[
 (b+1)|H|+bD.                                            \tag{1}
\]
The lift inserts a copy of \(H\) at each end and between
consecutive middles.

\begin{lemma}\label{lem:short}
If the original action is mortal, the returns with \(|w|\le d^2\)
generate a mortal monoid.
\end{lemma}
\begin{proof}
If that monoid were zero-free, let \(J\) be a minimum-rank
idempotent in it, obtained by powering a minimum-rank product.
Every short corner \(J T(w)J\) restricts to an invertible map of
\(\im J\). The invertible restrictions from the full corner form
a finite group and preserve a positive definite inner product.
For a fixed unit vector \(x\) in \(\im J\), the observation
\(1-\|J Q M_w P x\|^2\) vanishes for \(|w|\le d^2\).
It is linear on the orbit of \((1,Px(Px)^{\mathsf T})\) in one
constant coordinate and the space of symmetric \(d\)-square
matrices. This space has dimension at most \(1+d^2\). Span
stabilization would make the observation vanish for every word,
contrary to an original zero product.
\end{proof}

Put the symmetric convex hull of the return orbit of a basis in
John position. The unit ball is contained in the hull, and the
hull is invariant under the finite return monoid. John's
contact decomposition \cite{john} is
\(I_k=\sum_i c_i u_i u_i^{\mathsf T}\), with \(u_i\) unit vectors
in the polar hull, \(c_i>0\), and \(\sum_i c_i=k\).
For every return product \(A\), \(A^{\mathsf T}u_i\) remains in
the polar hull and has norm at most one. Thus \(\|A\|_\Frob^2\le k\).

The stable rank \(\srank A\) is the rank of \(A^k\), or equivalently
the algebraic multiplicity of the nonzero eigenvalues. Those
eigenvalues are roots of unity, since the monoid is finite.

\begin{lemma}\label{lem:difference}
Suppose \(A,B\) belong to the return monoid, \(\srank A\ge k-\Delta\),
and \(\rank(A-B)\le\Delta\). Then
\(\|A-B\|_\Frob\le(2+\sqrt5)\sqrt\Delta\).
\end{lemma}
\begin{proof}
In complex unitary Schur form write \(A=D_0+N\), where
\(\|D_0\|_{\mathrm{op}}\le1\) and \(\|N\|_\Frob^2\le\Delta\).
Indeed \(\|D_0\|_\Frob^2=\srank A\) and \(\|A\|_\Frob^2\le k\).
On the orthogonal complement of \(K=\ker(A-B)\), a subspace
of dimension at most \(\Delta\), the restriction of \(A\)
has Frobenius norm at most \(2\sqrt{\Delta}\).
Its squared norm on \(K\) is at least \(k-5\Delta\).
The matrices agree on \(K\), so the bound \(\|B\|_\Frob^2\le k\)
leaves squared norm at most \(5\Delta\) on \(K^\perp\) for \(B\).
The triangle inequality on that complement proves the claim.
\end{proof}

\section{Cut and Gaussian estimates}

A Euclidean lattice is weakly stable if all its positive-rank
sublattices have covolume at least one in their spans. For a
lattice \(\Lambda\) and a subspace \(U\) rational relative to
\(\Lambda\), put \(\delta(U)=\covol(\Lambda\cap U)\) and
\(\delta(0)=1\). At scale \(g>0\) let \(U_g\) minimize
\(\delta(U)/g^{\dim U}\), taking the largest minimizer. Denote
the left limit at \(g\) by \(U_{g-}\).

\begin{lemma}\label{lem:cuts}
The cuts \(U_g\) form a nested finite flag from zero to the
whole space. Let \(\pi_{g-}\) be orthogonal projection off
\(U_{g-}\). Then \(g^{-1}\pi_{g-}\Lambda\) and
\(g(\Lambda\cap U_g)^*\) are weakly stable.
\end{lemma}
\begin{proof}
In each dimension the minimum exists by discreteness of the
exterior lattice. The lattice covolume inequality
\[
  \delta(U+V)\delta(U\cap V)\le\delta(U)\delta(V)
\]
follows by projecting off \(U\cap V\), joining bases, and
saturating the resulting sum. Hence the sum of two minimizers at
one scale is again a minimizer. If \(g<h\), compare the
minimizers at \(g,h\) with their intersection and sum,
respectively. If the smaller-scale minimizer were not contained
in the other, the product of the two costs would decrease by a
factor at most \((g/h)^{\dim U_g-\dim(U_g\cap U_h)}<1\).
Thus the flag is nested and has finitely many breaks. The
left-limit cut is also a minimizer at scale \(g\).

For a superspace \(W\supseteq U_{g-}\) the quotient lattice
has covolume \(\delta(W)/\delta(U_{g-})\ge
g^{\dim W-\dim U_{g-}}\). This proves the first stability
statement by saturation of projected sublattices. For a subspace
\(V\subseteq U_g\), the quotient lattice has covolume
\(\delta(U_g)/\delta(V)\le g^{\dim U_g-\dim V}\).
A saturated sublattice of the dual comes from dualizing such
a quotient. This proves the second claim.
\end{proof}

Set \(\rho_s(\Gamma)=\sum_{x\in\Gamma}e^{-\pi\|x\|^2/s^2}\).
For a weakly stable lattice \(\Gamma\) of rank \(N\), we use
\(\rho_s(\Gamma)\le3/2\) at
\(s=c\log^{-\gamma/2}(2+N)\), for a small absolute constant
\(c>0\). Here \(\gamma=1\) follows from the Gaussian-mass
estimate of Letwin, Reis and Rothvoss
\cite[Corollary 4.4 and the proof of Theorem 1.7]{lrr}.
The value \(\gamma=2\) follows from the reverse Minkowski
theorem of Regev and Stephens-Davidowitz
\cite[Theorem 1.2]{rsd}. In particular if \(N\le d^2\), a
ball of radius \(R_0\) contains at most
\(\exp(O((1+R_0^2)L^\gamma))\) lattice points, by comparing
each term to \(e^{-\pi R_0^2/s^2}\).

\begin{lemma}\label{lem:coset}
Suppose \(\rho_{1/s}(\Gamma^*)\le3/2\) for a full lattice
\(\Gamma\) in its Euclidean span. For any coset of \(\Gamma\),
let \(X\) be sampled from it with weights proportional to
\(e^{-\pi\|X\|^2/s^2}\). For every linear map \(B\) from that
space to a Euclidean space there is a representative with
\(\|BX\|^2\le C s^2\|B\|_\Frob^2\) for an absolute \(C\).
\end{lemma}
\begin{proof}
By Poisson summation the Gaussian mass of any translate of
\(\Gamma\) is between \(1/2\) and \(3/2\) times the
zero-frequency term \(s^N/\covol(\Gamma)\).
Completing the square yields
\[
 \mathbb E e^{t\langle u,X\rangle}
 \le3\exp\bigl(s^2t^2\|u\|^2/(4\pi)\bigr)
\]
for every \(u\) and \(t\in\R\). For a unit vector, integrating
the two-sided tail gives \(\mathbb E|\langle u,X\rangle|^2
\le C s^2\). Apply this to the rows of \(B\), with their own
norms, to bound \(\mathbb E\|BX\|^2\). Some representative
attains at most that mean.
\end{proof}

\section{Rank loss from the first cut}

For the rational return monoid choose a full invariant lattice
\(\Lambda\), such as the integer span of all images of a rational
basis. Transport the rational structure and this lattice along the
change to John coordinates. Arithmetic remains in rational lattice
bases. The lattice \(\Gamma=\sum_w M_wP\Lambda\) in its
rational span is finitely generated because the action is finite,
and invariant under the original generators. Also
\(P\Lambda\subseteq\Gamma\) and \(Q\Gamma\subseteq\Lambda\).
Thus the reduced return on \(\bar V=\Lambda/2\Lambda\) depends
linearly on the word matrix acting on \(\Gamma/2\Gamma\).
The latter is a linear word state of dimension at most \(d^2\).
Span stabilization implies that the reduced returns with middle
length at most \(d^2\) span the reduced return algebra, with the
identity adjoined.

Fix an integer \(\Delta\ge1\). Use a horizon
\[
 D=\left\lceil\exp(C_0(1+\Delta)L^{2\gamma+1})\right\rceil
\]
with a sufficiently large absolute \(C_0\). Call the middles of
length at most \(D\) short. Suppose that every product of at most
\(3d\) short returns has stable rank at least \(k-\Delta\).
The case of a smaller stable rank is handled at the end.

Take a simple factor \(V_0=W/Z\) of the action on \(\bar V\).
The short returns act irreducibly on the factor since they
span all reduced returns. Some short return \(a\) is singular
there, by Lemma~\ref{lem:short}. Take a positive idempotent
power \(E=a^\omega\) in the finite return monoid.
It has rank at least \(k-\Delta\) over \(\Q\), and \(F=I-E\)
acts as a nonzero idempotent on the factor.

Reduce the lattice cut \(\Lambda\cap U_g\), intersect with
\(W\), and project to \(W/Z\). Take the first scale \(g\)
where this induced cut is nonzero. Thus the induced cut at
\(g-\) is zero. Choose a lift \(v\in\Lambda\cap U_g\)
of a nonzero vector in the factor at \(g\). If \(m=\dim V_0\),
there is a product \(R\) of at most \(m-1\) short returns
with \(x_0=F R v\) nonzero on the factor, by irreducibility
and span growth.

For any product \(U\) of at most \(2m\) short returns, apply
Lemma~\ref{lem:difference} to \(A=U R\) and \(B=U E R\).
The unmodified \(A\) has high stable rank by the assumed
horizon condition. Both are elements of the finite monoid and
their difference has rank at most \(\Delta\). Hence
\(\|U F R\|_\Frob=O(\sqrt\Delta)\).

In Lemma~\ref{lem:coset} use the coset
\(v+2(\Lambda\cap U_g)\) and \(s=C_1 g L^{\gamma/2}\).
Writing \(\Lambda_{\mathrm{in}}=\Lambda\cap U_g\), we have
\(\rho_{1/s}((2\Lambda_{\mathrm{in}})^*)=
\rho_{2g/s}(g\Lambda_{\mathrm{in}}^*)\).
Lemma~\ref{lem:cuts} and the Gaussian mass bound apply to the
last lattice for sufficiently large \(C_1\).
Apply the lemma to \(B=\pi_{g-}U F R|_{U_g}\).
For each \(U\) this gives a representative \(X\) with
\[
       \|\pi_{g-}UFR X\|^2=O(g^2\Delta L^\gamma).
\]
Every such \(X\) has the residue of \(v\). If two projected
outputs agree, the difference of their unprojected outputs
lies in \(\Lambda\cap U_{g-}\). Their residues both lie in
\(W\); the induced left cut is zero in \(W/Z\). Therefore
the corresponding factor vectors \(U x_0\) agree. Counting
the projected outputs in the weakly stable lattice
\(g^{-1}\pi_{g-}\Lambda\) bounds the number of possible \(U x_0\)
by \(\exp(O((1+\Delta)L^{2\gamma}))\).

\begin{lemma}\label{lem:interpolation}
On a set of \(A\) binary vectors every function has a
polynomial representative of degree at most \(\lfloor\log_2 A\rfloor\).
\end{lemma}
\begin{proof}
Keep independent squarefree monomial evaluations in graded
lexicographic order. A dependence of a divisor on earlier
terms would, after multiplying and reducing squares, give
a dependence of the multiple on earlier terms. Every divisor
of a kept monomial is therefore kept. A degree-\(j\) monomial
has \(2^j\) divisors, and the evaluations span all functions
by using point indicators.
\end{proof}

Starting at the identity on the factor, let \(G\) be the
current short-return product. If its image is nonzero, choose
\(S\) of at most \(m-1\) short factors with \(G Sx_0\ne0\).
The orbit of \(x_0\) spans the factor, so this choice exists.
Test whether \(T(w)G Sx_0=0\) by Lemma~\ref{lem:interpolation}
on the counted set with zero included. The test is a polynomial
of degree \(O((1+\Delta)L^{2\gamma})\) in the reduced ambient
word state. For any short \(w\) the observable is among the
counted outputs because \(T(w)G S\) uses at most \(2m\) factors.

The squarefree monomials of degree at most \(b\) on a binary
state of dimension \(N\) form a linear representation under
letter extension, by substitution and reduction of squares.
There are at most \((N+1)^b\) such monomials. An original
zero word passes the polynomial test. Span stabilization
therefore gives a passing word within \(D\). The observation
has its literal meaning there, so prepending \(T(w)\) drops
rank on the factor. After at most \(m\) successes the factor
is killed.

The concatenated factor killers use at most \(k\) short
returns. The product acts nilpotently modulo two, since its
action on every quotient in a composition series vanishes.
It also acts nilpotently over \(\Q\). Otherwise the highest
nonzero characteristic coefficient would be a rational product
of nonzero roots of unity up to sign, hence \(1\) or \(-1\).
That coefficient would remain nonzero modulo two. Taking the
\(k\)-th power gives an actual zero.

If a tested return product has stable rank below \(k-\Delta\),
its \(k\)-th power instead supplies an actual rank decrease
of at least \(\Delta\). In either case the lift (1) uses a
polynomial number of copies of the current \(H\) and middles
of length at most \(D\). It multiplies \(|H|+D\) by at most a
polynomial in \(d\). At most \(1+d/\Delta\) batches are needed,
so
\[
 \log(1+\ell_0)
 =O\bigl(\Delta L^{2\gamma+1}+(1+d/\Delta)L\bigr).
\]
Take \(\Delta\) to be the integer ceiling of \(\sqrt d/L^\gamma\)
in the asymptotic range, and use the same proof with \(\Delta=1\)
in the remaining bounded dimensions. This proves
Theorem~\ref{thm:main}.

\section{Attaining the ordinary minimum}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Let \(H\) be a current word of rank \(k>s\) and use the same
return monoid. Its least rank is \(s\): every return lifts
with two copies of \(H\), and a middle of original rank \(s\)
has return rank at most \(s\). The returns with middle length
at most \(d^2\) also have minimum \(s\) among their products.
Otherwise use their higher minimum idempotent in the proof of
Lemma~\ref{lem:short}. The corner of a middle of original rank
\(s\) has a nonzero kernel there. Choose the tested unit vector
in this kernel for the same contradiction. The short sandwich
also gives the elementary logarithmic bound \(O(b+L)\) by
at most \(b\) strict drops.

For any finite rational product its stable rank is unchanged by
reduction modulo two on an invariant full lattice. The coefficient
of the lowest-degree nonzero term of the characteristic polynomial
is \(1\) or \(-1\). The minimum stable rank
of the monoid generated by the returns of middle length at most
\(d^2\) is \(s\), since powers realize
stable ranks as ordinary ranks. On the binary simple factors
write \(s_i\) for their ordinary minima on these returns
and their products. Stable rank adds across the factors of
a block triangular product, so every stable rank is at least
\(\sum_i s_i\). Conversely concatenate a minimum word for each
factor. Its ordinary rank on every factor is its minimum,
hence its total stable rank is at most \(\sum_i s_i\).
Thus \(\sum_i s_i=s\). The minimum on the full return monoid
is also \(s\). Applying the same argument to the full returns
shows that increasing the available middle length cannot
decrease any individual \(s_i\).

A factor with \(s_i<\dim V_i\) has a singular generator
of middle length at most \(d^2\), so the first-cut
construction applies. If the current factor product \(G\)
has rank above \(s_i\), choose \(s_i+1\) independent vectors
\(G S_j x_0\), where each \(S_j\) uses at most
\(\dim V_i-1\) short returns. This is possible by orbit spanning.
Some nonempty binary sum \(y\) of these vectors is killed
by a minimum product on that factor, by linear dependence
of their images. The sum \(y\) is nonzero.
That minimum product is a product of returns and therefore
is a single, possibly long, return with the anchor inserted
between its middles.

Test \(T(w)y=0\) on the counted set of possible sums,
including zero. Multiplying the bounds for the individual
\(T(w)G S_j x_0\) increases the logarithmic count by at most
\(s_i+1\le s+1\). Thus the zero test has degree
\(O((s+1)(1+\Delta)L^{2\gamma})\) and succeeds at a short
word when \(\log D=O((s+1)(1+\Delta)L^{2\gamma+1})\),
with a large enough constant. The factor budget and the
norm argument are the same as in the mortality proof.
Each success strictly lowers rank until the factor attains
\(s_i\).

Concatenate the factor minima and take a \(k\)-th power.
The stable-rank identity makes its ordinary rank \(s\) in
the rational return action. If a tested product instead falls
below the stable-rank threshold, take a power and lift the
resulting \(\Delta\) rank loss as before. There are at most
\(1+b/\Delta\) batches. Balancing the horizon cost against
these copies gives the stated bound for \(\gamma=1\) and
\(\gamma=2\), with the elementary bound when the balancing
value of \(\Delta\) is below one.
\end{proof}

\section{Tame rational actions}

\begin{proof}[Proof of Corollary~\ref{cor:tame}]
Take a common rational invariant flag with irreducible quotients.
On each quotient the word algebra has nondegenerate trace pairing.
Indeed the radical of a faithful irreducible algebra is zero, and
the trace on its scalar extension to a splitting field is a
positive integral combination of the simple matrix traces.
Every word trace on the quotient is an integer in
\([-\dim V,\dim V]\), since it is rational and is a sum of zero
and roots of unity. Pairing with a basis of word matrices
therefore shows that the quotient word monoid is finite.
This is the standard finite-diagonal reduction for tame actions
\cite[Lemma 8.5]{abs}.

Let \(s_i\) and \(\ell_i\) be the separate minimum ranks and
shortest attaining lengths. Then \(s=\sum_i s_i\) is a lower bound
on every rank, by the flag. An ordered concatenation of the
quotient witnesses attains \(s\). For two upper triangular blocks,
multiply \(X\) minimizing the top-left block by \(Y\) minimizing
the bottom-right block. Split the product into the summand
through the first block and the summand through the second.
The first factors through the top-left block of \(X\), and the
second through the bottom-right block of \(Y\). Their ranks are
at most the two separate minima. Induction gives the claim on
the flag. This block argument also appears in \cite[Section 3.2]{km}.
The resulting length is at most \(\sum_i\ell_i\). Each quotient
has dimension at most \(d\), minimum at most \(s\), and rank
deficit at most \(b\). Apply Theorem~\ref{thm:ordinary} to each.
The logarithmic cost of summing at most \(d\) lengths is absorbed
in both terms of that bound.
\end{proof}

\section{Nonnegative actions}

\begin{proof}[Proof of Corollary~\ref{cor:nonnegative}]
Order the strongly connected components of the union of the
letter supports to obtain a common block triangular
representation. Consider one component of dimension \(b\).
On it, any nonzero matrix entry can be linked back by a word with
a positive entry in the reverse position. If \(P\) is a
least positive rank product, a connector \(B\) gives
\(P B P\ne0\). This has the same rank as \(P\), so \(PB\)
acts invertibly on its image. A positive power of \(PB\)
is an idempotent \(E\) of that rank.

The nonzero restrictions of \(E S E\) form a finite group on
\(\im E\), where \(S\) is the component monoid. Take a fixed
nonzero vector \(v\) in the positive cone generated by the columns
of \(E\), by averaging \(E\mathbf 1\) over the group. The terms
are nonnegative and the term from the identity is nonzero.
Fix a row \(f\) with \(f(v)=1\). For \(Y\in S\) let \(c_Y\) be
the column indexed by \(X\in S\) with entries \(f E X Y v\).
These entries are zero or one, because the local contact is
zero or fixes \(v\). Factorization through the \(b\)-space
bounds the real rank of this table by \(b\), and finite
minors give the same rank bound over \(\Q\).
Left multiplication \(c_Y\mapsto c_{A Y}\) defines a rational
linear action on the column span by reindexing the rows.
It is finite since every word maps a fixed column basis to
members of a finite set of columns.

Every zero word gives a zero map in this representation.
For every surviving word \(M\), strongly connected support
gives \(X,Y\) with \(E X M Y E\ne0\), by bridging positive
entries at each end. Then \(f E X M Y v=1\). Thus the zero
languages agree on the supplied letters. Apply
Theorem~\ref{thm:main} to this rational representation of
dimension at most \(b\). Kill the diagonal support components
from the top quotient of the common invariant flag downwards.
Their costs add, and there are at most \(d\) components.
\end{proof}

\section{Rational traces}

\begin{proof}[Proof of Theorem~\ref{thm:traces}]
Pass to the direct sum of the complex composition factors.
The resulting algebra has nondegenerate trace pairing
because its trace is a positive integral combination of
the usual trace pairings on full matrix blocks. Choose a
complex basis of word matrices. Its trace Gram matrix and
the pairings of each word against the basis are rational.
Thus every word has rational coordinates in that basis.
Their rational span is a semisimple rational algebra.

Fix one rational simple component \(A=M_t(D)\), where \(D\)
is a division algebra of degree \(m\) over its center \(K\).
Write \(h=[K:\Q]\) and \(n=tm\). The \(h\) conjugate split
blocks each have size \(n\) and occur in the original diagonal
action, so \(hn\le d\). For an element of \(A\), zero is
equivalent to zero on any one split block.

The faithful rational module \(D^t\) has dimension \(hnm\le dm_*\).
Apply Theorem~\ref{thm:main} to the image of the word monoid on this
module. Its shortest zero word has log-length
\(O(\sqrt{dm_*}\,L^2)\), since the module has dimension at most \(dm_*\)
its logarithm is \(O(L)\): indeed \(hn\le d\) and \(m\le n\le d\), so
\(hnm\le d^2\). Faithfulness makes this word zero on the simple
component and hence on its split blocks.

Concatenate zero words for the complex composition
quotients in flag order. There are at most \(d\) of them.
Summing their word lengths adds at most \(O(L)\) on the
logarithmic scale.
\end{proof}

\section{An absolutely irreducible cubic benchmark}

We record a strengthening of the receiving scope of Su's
construction \cite{su}. The clock and the length calculation
are his. An added semilinear action gives absolute
irreducibility while retaining exactly two rational letters.

\begin{theorem}\label{thm:absolute}
For coprime \(p,q>1\) and \(r\ge0\), there are two rational
matrices in dimension \(d=2(p+q+r-1)\) generating a finite
monoid and the full rational matrix algebra. Their exact
shortest zero length is \((r+1)pq+1\).
\end{theorem}
\begin{proof}
Let \(K=\Q(\zeta)\) with \(\zeta^2-\zeta+1=0\).
Use clock coordinates \(x_0,\ldots,x_{p-1}\) and
\(y_0,\ldots,y_{q-1}\), and a tail of \(r\) coordinates \(z\).
Work on the \(K\)-space \(W\) given by \(\sum x=\sum y\).
Let \(A\) rotate the two clocks independently and fix the tail.
The injection \(J:K^{r+1}\to W\) puts the first core coordinate
at the head of both clocks and puts the remaining coordinates
on the tail. Define \(L_0(x,y,z)=(f(x,y,z),z)\), where
\[
       f=\sum x+(\zeta-1)x_{p-1}-\zeta y_{q-1}.
\]
Then \(L_0J=I\). Let \(T_0\) cycle the \(r+1\) core positions,
and \(H=J T_0 L_0\). The return \(H A^t J\) rotates the core and
multiplies its first position by
\[
 c(t)=1+(\zeta-1)\mathbf1_{p\mid t+1}
                  -\zeta\mathbf1_{q\mid t+1}.
\]
Its values are \(1,\zeta,1-\zeta,0\). The first \(H\) has the
full core as its image. A gap between two \(H\)'s kills at
most one core position, only if \(pq\mid t+1\).
At least \(r+1\) such gaps are needed, and consecutive
smallest lethal gaps visit every position. This gives the
exact length.

View \(W\) over \(\Q\), let \(C\) conjugate its \(K\)-coordinates,
and supply \(B=A C\) and \(H\). Conjugation commutes with
\(A,J,T_0\). Moving all conjugations to the right of a word
replaces some \(H\)'s by \(\bar H=J T_0\bar L_0\).
It keeps every gap and its zero mask, since the core
coefficient is \(c(t)\) or \(\overline{c(t)}\).
The outer shifts have finitely many possibilities and
the nonzero core weights are sixth roots of unity. This
proves finiteness and preserves the exact length.

Write \(s=Je_0\), where \(e_0\) is the first core vector,
and \(P_0=s f\). If \(pq\) is odd, \(B^{pq}=C\) and
\(A=B C\). Sandwiching the differences of \(H A^t H\)
at \(t=0,p-1\) from its value at \(pq-1\) by \(H^r\)
gives \(P_0,\zeta P_0\), because \(T_0^{r+1}=I\).
Left and right products supply the \(K\)-linear
rank-one maps \(A^a s f\) and \(s f A^b\), and the
tail rows and columns follow from powers of \(H\).
Coprimality makes the left orbit span all clock
differences and the common head. Differences of the
right rows give both sets of clock-coordinate differences.
Their average has nonzero coefficient
\(1+(\zeta-1)/p-\zeta/q\) on \(\sum x=\sum y\).
The two spans therefore generate all \(K\)-linear
endomorphisms.

If \(pq\) is even, exchange the clocks and conjugate
\(\zeta\) if needed, so \(p\) is even and \(q\) odd.
This leaves the readout on \(W\) unchanged. Define
\(K_0=s\bar f C\). Now the differences
\[
 \begin{split}
 H^r(HB^{q-1}H-H^2)H^r&=-\zeta P_0,\\
 H^r(HB^{p-1}H-HB^{pq-1}H)H^r&=\zeta K_0
 \end{split}
\]
use respectively even and odd gaps with cancelling
tail actions. We have \((\zeta K_0)^2=P_0\) and
\((\bar\zeta P_0)(\zeta K_0)=K_0\), so the algebra
contains the \(K\)-multiples of both maps. Multiplying
on the left by \(B^a\) after choosing \(P_0\) for even
\(a\) or \(K_0\) for odd \(a\) gives \(A^a s f\).
On the right it gives \(s f A^b\) for even \(b\) and
\(s\bar f A^b\) for odd \(b\).
Their differences give all \(y\)-coordinate differences
and the differences within each parity among the
\(x\)-coordinates. The two averages, on the odd and even
\(x\)-coordinate sums in that order, have rows
\((a+c,a)\) and \((\bar a,\bar a+\bar c)\), with
\(a=1-\zeta/q\), \(c=2(\zeta-1)/p\), and determinant
\((2/p)(2/p-1-1/q)\ne0\). Together with the tail rows
this also gives the full right span, so all \(K\)-linear
endomorphisms occur in the generated algebra.

Finally the \(K\)-linear endomorphisms and their products
with \(C\) span the full rational endomorphism space.
In the even case, multiplying the nonzero semilinear
map \(K_0\) on both sides by \(K\)-linear endomorphisms
supplies all such products with \(C\).
\end{proof}

For \(p=m,\ q=m+1,\ r=m-1\), this gives dimension \(6m-2\)
and exact length \(m^2(m+1)+1\). The smaller example
\((p,q,r)=(34,35,34)\) has \(d=204\) and length
\(41{,}651>204^2\). The general order gap persists over
the absolutely irreducible rational actions.

\section*{Formal verification}

The standalone Lean 4.37.1 project formalizes the numbered results
and the complex mortality bound in Appendix~A. Its
\href{https://github.com/egilburg/aimath/blob/871ef83be16ef32026a84d8ce0e5f82767565f72/shorter_subexponential_mortality/verification/CLAIM_MAP.md}{claim map} identifies the corresponding
declarations, including the supporting lemmas. The main bounds use
universal constants and count word length in the supplied alphabet.
The weaker \(L^3\) estimates are also checked; Lean derives them from
the stronger \(L^2\) estimates. Su's original clock is credited
separately \cite{su}.

\appendix
\section{The squarefree trace estimate}

The estimate in this appendix is the earlier project
trace-volume argument \cite{trace}. It applies without a
trace-field hypothesis. If a finite mortal complex action has
dimension \(n\), it gives
\[
 \log(1+\ell_0)
   =O\big(n^{2/3}\log^{4/3}(2n)\big).                 \tag{2}
\]
We include the proof for general finite mortal complex actions.

\begin{lemma}\label{lem:volume}
Let \(y_1,\ldots,y_t\) be linear forms of norm at most
\(B>0\) on a complex Hilbert space. For \(1\le q\le t/4\),
let \(N=\binom tq\), and let \(x_1,\ldots,x_N\) be vectors.
For an absolute constant \(C\),
\[
 \left|\det\left[\prod_{i\in I}y_i(x_j)\right]_{|I|=q,\,j}\right|
 \le
 \left(\frac{(CB)^q}{\sqrt{q!}}\right)^N
 \prod_{j=1}^N\|x_j\|^q .
\]
\end{lemma}
\begin{proof}
Let \(Y\) have rows \(y_i\). In the degree-\(q\) symmetric
tensor power of \(\mathbb C^t\), the normalized squarefree
monomials form an orthonormal basis of a subspace \(\mathcal D\)
of dimension \(N\). The entries of the determinant, multiplied
by \(\sqrt{q!}\), pair the images of this basis under
\(\operatorname{Sym}^q Y^*\) with the vectors \(x_j^{\otimes q}\).
It suffices to bound the volume of these basis images.

Take an eigenbasis of \(YY^*\) with eigenvalues \(\sigma_i^2\).
The normalized monomials in that basis have orthogonal images
of norms \(\prod_i\sigma_i^{\alpha_i}\). Expand the unit
exterior product of \(\mathcal D\) in the corresponding
monomial exterior basis. A nonzero coefficient uses \(N\)
monomials whose coordinate functions are independent on
\(\mathcal D\). For fixed \(i,j\), the coordinates with
\(\alpha_i\ge j\) factor through the \(j\)-th directional
derivative in the variable \(i\) of the new basis. In the
original coordinates this derivative takes squarefree
polynomials of degree \(q\) to squarefree polynomials of
degree \(q-j\). Thus at most \(\binom{t}{q-j}\) of the chosen
monomials have \(\alpha_i\ge j\). Their total weight \(w_i\)
in variable \(i\) is at most \(2qN/t\), by summing this
geometrically decreasing bound over \(j\ge1\).
Since \(\sum_i\sigma_i^2\le tB^2\) and \(\sum_i w_i=qN\),
\[
 \prod_i\sigma_i^{w_i}
 \le B^{qN}\exp\!\left(\sum_i w_i\sigma_i^2/B^2\right)
 \le (e^2 B)^{qN}.
\]
This bounds the volume, as the exterior images are orthogonal.
Pairing with the column vectors now gives the lemma.
\end{proof}

\begin{proof}[Proof of (2)]
It suffices to work on one irreducible complex composition
quotient and concatenate in flag order. Let \(n\) be its
dimension and \(H\) the current word of rank \(k>0\).
Use the compressed return monoid as in (1). Its action is
irreducible because the orbit of \(Px\) spans the ambient
space for every nonzero \(x\) and \(Q\) is onto. By Burnside's
theorem the returns span the full \(k\)-square algebra.
Those with middle length at most \(n^2\), together with the
identity, suffice by ambient span growth. Call this the
initial menu. Lemma~\ref{lem:short} holds over \(\mathbb C\)
using \(xx^*\) and the real space of Hermitian matrices.
The norm bound and Lemma~\ref{lem:difference} also hold:
use the invariant balanced convex hull of the orbit of
a Euclidean ball. Its John ellipsoid is Hermitian by
uniqueness and phase invariance, and the real Frobenius
formula divides by two to give the complex one.

Put \(L_n=\log(2n)\). Choose \(\Delta\ge1\), set
\(\delta=\min\{\Delta,k\}\), and call returns short when the
middle length is at most
\(D=\lceil\exp(C_0\Delta^2\log(2\Delta)L_n)\rceil\).
Suppose every product of at most \(\delta+2\) short returns
has stable rank greater than \(k-\delta\).
Choose a least positive rank idempotent \(e\) by linking a
least-rank product to itself through the full matrix span,
then taking an idempotent power. The nonzero \(eSe\)
restrictions form a finite group on \(W=\im e\), with an
invariant Hermitian metric. Some product of initial returns
kills \(e\) on the left. In the last step it kills a nonzero
column frame \(C_0=P_0|_W\), for \(P_0\) in the return
monoid, by an initial return \(a\). Dually a nonzero row
frame \(R_0=eQ_0\), with \(Q_0\) in that monoid, is killed
on its right by an initial return \(b\).
Set \(F=I-a^\omega\) and \(G=I-b^\omega\) for positive
idempotent powers. They have ranks less than \(\delta\)
and satisfy \(FC_0=C_0\) and \(R_0G=R_0\).

Fix a unit vector \(u\) of \(W\). Form the vectors
\(TC_0u\) for products \(T\) of at most \(\delta+1\) short
returns, and add zero. Select at most \(k\) initial
matrices \(U_i\) so that the rows of all \(R_0U_i\) span
the dual. This is possible by the full matrix span. The
profile with entries \(\|R_0U_iTC_0u\|^2\) is binary
because each contact on \(W\) is zero or a group element.
The zero profile detects the zero vector.

Suppose \(t\) bits realize all \(2^t\) patterns. Choose a
basis \(FA_jG\) of \(FM_k(\mathbb C)G\) from the initial
menu. Its size \(a_0\) is at most \(\Delta^2\).
Each tested bit is a quadratic polynomial in the coordinates
\(z_{ij}(T)=\tr(FA_jG U_iT)\) and their conjugates.
Indeed each component of \(R_0U_iTC_0u\) is linear in
these traces, since \(FC_0=C_0\) and \(R_0G=R_0\).
All functions of the \(t\) bits therefore lie in the span
of monomials of degree at most \(2t\) on the \(2a_0t\)
coordinates. Choose an independent monomial basis greedily
in graded lexicographic order. It contains at least \(2^t\)
terms, and every divisor of a selected monomial is selected
by the argument of Lemma~\ref{lem:interpolation}, now without
reducing powers. If the maximum support size is \(v\), then
\[
  2^t\le\sum_{j=0}^v\binom{2a_0t}{j}\binom{2t}{j}.
\]
For \(v\le t\) the right side is at most
\((8e^2a_0(t/v)^2)^v\), by the binomial coefficient bound
and a sum of at most \(v+1\le 2^v\) terms.
Taking logarithms gives \(t=O(v\log(2a_0))\).
The same conclusion is immediate for \(v>t\).
Among the variables of a selected support of size \(v\),
at least \(v/2\) are all traces or all conjugates of traces.
Conjugate a relation if necessary. We obtain \(p\ge v/2\)
trace coordinates whose squarefree products are independent
on the tested points.

For \(p\ge4\), set \(q=\lfloor p/4\rfloor\).
There is a nonzero evaluation determinant \(\beta\) of
the degree-\(q\) squarefree products on \(\binom pq\) tested
points. All its entries are algebraic integers. Expanding
\(F\) and \(G\) expresses the traces as signed sums of
traces of monoid products, hence of roots of unity. Some
conjugate of \(\beta\) has absolute value at least one.
Extend that embedding to an automorphism of \(\mathbb C\)
and transport the selected trace determinant and the action.
Products and ranks are preserved. Choose John position
anew for the resulting returns. Factor each entry before the squarefree
products through
\(X_T=TF\) and \(y_{ij}(X)=\tr(A_jG U_iX)\).
The Frobenius norm of \(X_T\) is \(O(\sqrt\Delta)\) by
Lemma~\ref{lem:difference}. That lemma also bounds
\(\|y_{ij}\|\) by \(O(\sqrt\Delta)\): the difference is
between \(A_jU_i\) and \(A_j b^\omega U_i\), and its
rank is at most \(\Delta\).
Lemma~\ref{lem:volume} now implies
\(1\le ((C_1\Delta)^q/\sqrt{q!})^{\binom pq}\).
Thus \(p=O(\Delta^2)\). This includes \(p<4\), and gives
\(t=O(\Delta^2\log(2\Delta))\).

The zero-profile indicator on the counted profiles has a
polynomial representation of degree at most \(t\), where
\(t\) is the largest number of bits realizing all patterns.
Indeed all squarefree divisors of a retained monomial on
\(j\) bits are independent, so all \(2^j\) patterns occur.
At a current product \(B_0\) of fewer than \(\delta\) short
factors and of positive rank, some initial \(T_0\) gives
\(y=B_0T_0C_0u\ne0\). Apply the zero-profile test to \(T(w)y\).
For short \(w\) its profile is among those counted. An
original zero word satisfies the test even if it exceeds
the horizon. The test is a polynomial of degree at most
\(2t\) in the real coordinates of the ambient word matrix.
Span growth of these monomials brings a success through
length \(\binom{2n^2+2t}{2t}-1\le D\), by choice of \(C_0\).
Thus a short return kills \(y\) and strictly lowers the
current rank. Repeating at most \(\delta\) times contradicts
the stable-rank assumption.

It follows that a product of at most \(\delta+2\) short
returns has stable rank at most \(k-\delta\). Its
\(\delta\)-th power drops at least \(\delta\) ordinary ranks,
since ranks strictly decrease with each power until
stabilization. Equation (1) charges all copies of \(H\)
and the middles. It multiplies \(|H|+D\) by at most
\(1+\delta(\delta+2)\) at this step. There are at most
\(1+n/\Delta\) batches. The resulting logarithmic length
is
\[
 O\big(\Delta^2\log(2\Delta)L_n+
       (1+n/\Delta)\log(2\Delta)\big).
\]
Choose \(\Delta=\lceil(n/L_n)^{1/3}\rceil\) to prove (2).
\end{proof}

\begingroup
\raggedright

\endgroup
\end{document}